\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1.1in,vmargin=1.03in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks,allcolors=blue!50!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Noiseless open cores and dimension on the real line},
  pdfauthor={Xuyang Peng}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\M}{\mathcal M}
\newcommand{\C}{\mathcal C}
\newcommand{\Sx}{\mathcal S}
\newcommand{\K}{\mathcal K}
\newcommand{\Ds}{D_{\Sigma}}
\newcommand{\nd}{\operatorname{dim}}
\newcommand{\topd}{\dim_{\mathrm{top}}}
\newcommand{\hd}{\dim_{\mathrm H}}
\newcommand{\pd}{\dim_{\mathrm P}}
\newcommand{\ad}{\dim_{\mathrm A}}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Noiseless open cores and dimension on the real line}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We prove Miller's conjecture that if an expansion of the real field does
not define the integers, every set definable in its open core has nowhere
dense boundary. On these sets, topological, Hausdorff, packing and
Assouad dimensions agree with the dimension given by coordinate projections.
For expansions of the real ordered additive group we prove Walsberg's
conjecture that the open core is noiseless in type~A. This conclusion persists
after naming arbitrary relations on every closed nowhere dense subset of
the line definable in the original structure. Over a dense open set we reduce real
quantifiers to quantifiers on moving nowhere dense sets. By transporting these sets together with their closed relations,
we prove a fiber dimension formula and obtain local $C^r$ sections
of projections on a dense open set for each finite $r$.
When no interval carries a definable copy of the ordered real field,
the sections can be chosen affine. This gives a sharp dimension bound
for families with pairwise dimension drop.
\end{abstract}

\section{Introduction}

Let $\M$ be a first-order expansion of $(\R,<,+)$, with real parameters
allowed throughout. Its \emph{open core} $\C=\M^\circ$ is the structure
generated by all $\M$-definable open sets in all finite arities
\cite{MS}. Equivalently, we name all the closed sets definable in $\M$.
Thus $\C$ defines the closure of every $\M$-definable set.
How much information can quantifiers recover from these closures?

Miller conjectured that for expansions of the real field there is an
exact arithmetic threshold for recovering a dense and codense set
\cite[Conjectures 2.3 and 2.4]{H}. We prove his conjecture and answer
the dimension question of Hieronymi and Miller
\cite[p.~21, \emph{Open issues and further directions}]{HM}.

\begin{mainthm}\label{main:field}
Suppose $\M$ expands the ordered real field and does not define $\Z$.
Every $\C$-definable $X\subseteq\R^n$ has nowhere dense boundary. For
each nonempty such $X$,
\[
 \topd X=\hd X=\pd X=\ad X=\nd X,
\]
where the dimensions on the left are topological, Hausdorff, packing
and Assouad dimension, and $\nd X$ is the largest $d$ for which a
coordinate projection of $X$ to $\R^d$ has interior.
\end{mainthm}

The hypothesis is necessary. If $\Z$ is definable, it is a closed
predicate in $\C$, and its quotients define the rationals. The same
threshold applies to expansions generated by constructible sets, that is,
finite Boolean combinations of closed sets. Such an expansion is
interdefinable with its open core by the theorem of Dougherty and Miller
\cite{DM}.\footnote{For a definable Boolean combination $X$ of $m$ closed
sets put $X_0=X$ and $X_{j+1}=\cl X_j\setminus X_j$. Membership in $X$
alternates on successive $X_j$ by nesting of their closures.
For $p\in X_{j+1}$ choose $q\in X_j$ so close that every one of the
$m$ closed sets containing $q$ contains $p$. At least one more contains
$p$, since the two points differ on $X$. Thus $X_{m+1}$ is empty.
Back substitution expresses $X$ using the definable closed sets
$\cl X_j$.}

\subsection*{The additive theorem}
A structure on the real line is \emph{noiseless} if each of its definable
sets has interior or is nowhere dense in its ambient Euclidean space.
Equivalently, every definable set has nowhere dense boundary. Indeed,
applying the dichotomy to $X\setminus\inter X$ shows that it is nowhere
dense, and $\partial X\subseteq\cl(X\setminus\inter X)\cup\partial(\inter X)$.

A \emph{dense $\omega$-order} is a definable subset of the line dense in
some nonempty open interval, together with a definable order of type
$\omega$. The latter order need have no relation to the order of the line.
Following Hieronymi and Walsberg \cite{HW}, we call $\M$ \emph{type~A}
if it defines no dense $\omega$-order.

The role of a nowhere dense set in our proof is to supply parameters
that can all be held fixed as the other variables move. This leads
to the following expansion of the open core. Put
\[
 \K=\{K\subseteq\R: K\text{ is closed, nowhere dense and definable in }\M\}.
\]
Write $\Sx$ for $\C$ expanded by predicates for \emph{all} subsets of
$K^m$, for all $K\in\K$ and all $m\ge1$. Finite unions in $\K$ allow
mixed products. No definability or regularity condition is imposed on
these additional predicates.

\begin{mainthm}\label{main:add}
For every expansion $\M$ of the real ordered additive group the following
are equivalent.
\begin{enumerate}
\item $\M$ is type~A.
\item $\C$ is noiseless.
\item $\Sx$ is noiseless.
\end{enumerate}
If these conditions hold, fix a formula, its real parameters, its
closed predicates and the sets $K$ supporting its additional predicates.
One closed nowhere dense $\C$-definable set contains the boundaries of
all its instances as the additional predicates vary.
\end{mainthm}

The implication from (1) to (2) is Walsberg's Conjecture~1
\cite[p.~9]{W}. For expansions of the real field, type~A is equivalent
to nondefinability of $\Z$ \cite[Fact~2.3]{W}. This follows as well
from \cite[Theorem~C]{FHW}. Failure of type~A then gives all compact
sets, in particular $\{0\}\cup\{1/n:n\ge1\}$. Conversely the integers
allow one to order the rationals by height, breaking ties by the usual
order.

Friedman and Miller \cite[Theorems A and B]{FM} studied the expansion
of an o-minimal structure by all relations on a set $E\subseteq\R$.
Their nowhere dense criterion assumes that every definable function
$\R^m\to\R$ in the initial structure sends $E^m$ to a nowhere dense set.
Theorem~\ref{main:add} gives an exact test with any base $\mathcal B$
generated by closed predicates over $(\R,<,+)$. The expansion by all
relations on $E$ is noiseless if and only if $E$ is nowhere dense and
$(\mathcal B,\cl E)$ is type~A. Indeed, the latter conditions suffice
by applying the theorem to $(\mathcal B,\cl E)$. Conversely this
structure is a reduct of the expansion, and if $E$ were dense in an
interval one could name a countable subset dense there.

Walsberg \cite[Theorem~2.10]{W} proved noiselessness for type~A
expansions of an o-minimal base by sets with zero-dimensional closures
and unary sets with nowhere dense boundaries. Here the base itself may
define a Cantor set, as in the real field example of Friedman, Kurdyka,
Miller and Speissegger \cite[Theorem~B]{FKMS}.

\subsection*{From the boundary to the fibers}
We use covering dimension for $\topd$, and take $\nd\varnothing=-\infty$
and $\R^0$ to be a point. A box is a product of nonempty open intervals unless
otherwise specified. We call $\M$ \emph{field-type} if on an open
interval, with its usual order, it defines an ordered field isomorphic
to the ordered real field.

\begin{mainthm}\label{main:geom}
Suppose $\M$ is type~A. For every nonempty $\Sx$-definable set $X$,
\[
 \topd X=\topd\cl X=\nd X.
\]
For every $\Sx$-definable map $f:X\to\R^m$,
\[
 \nd X=\max_{0\le j\le n}
 \bigl(\nd\{y\in f(X):\nd f^{-1}(y)=j\}+j\bigr),\qquad X\subseteq\R^n.
\]
For each integer $r\ge1$, $\nd X$ is the largest dimension of a
$C^r$ graph over a box in coordinate space contained in $X$.
If $\M$ is not field-type, the graph may be taken affine.
\end{mainthm}

The graphs in Theorem~\ref{main:geom} are ordinary graphs without
a definability requirement. To prove the lower bound on topological dimension we follow
a single point of a fiber over a box. We can do this even when that
point is surrounded by other points of the same fiber at every scale.

\subsection*{Prior work and the obstruction}
Fornasiero, Hieronymi and Walsberg proved a strong Baire category
theorem and developed dimension theory for $\Ds$ sets in type~A
\cite[Theorems D and E]{FHW}. This includes projections of constructible
sets. Hieronymi and Miller proved the metric dimension equality for
projections of closed sets over the real field \cite[Theorem~A]{HM}.
The difficulty with a general open-core formula is the alternation of
projection and complementation. A compact exhaustion projects to an exhaustion of
the image. The next quantifier may require one for its complement,
which the projection argument does not supply.

Walsberg proved that the open core is generically locally o-minimal
under NIP \cite[Theorem~C]{W}. And\'ujar Guerrero obtained
constructibility of the open core under $\mathrm{NTP}_2$
\cite[Theorem~A]{AG}. For the corresponding dimension results see
\cite[Theorems 10.10, 10.16 and 10.17]{W} and
\cite[Proposition~7.9]{AG}. The question before
\cite[Theorem~10.10]{W} asks for dimension equality in arbitrary
noiseless expansions. Here we use the specific generators of $\Sx$.
Our proofs use the standard real line,
in particular compactness of closed bounded intervals and connectedness
of intervals. The question for general restrained definably complete
ordered fields \cite[Conjecture~7.3]{F} remains open here.

\subsection*{The argument}
We keep track of what happens to the witnesses.
Consider a formula $\exists t\,\psi(x,t,z)$ where the coordinates of
$z$ already range over closed nowhere dense subsets of the line depending
on $x$. We first leave $t$ free. On a dense open set in $(x,t)$ the
induction hypothesis describes $\psi$ by closed relations on moving
nowhere dense sets. We show that these relations can be transported
together along connected components. Transport fixes the old inputs
$z$ when $x$ is fixed. Thus on an entire interval of $t$ one point
serves for \emph{all} choices of $z$. Retaining these points and all
exceptional witnesses leaves a new nowhere dense set. We apply induction
a second time to $\psi$, now with $t$ restricted to that set.

A point of a thin fiber can now be followed continuously over an
open box. This gives the sections in Theorem~\ref{main:geom}.
We construct the transport by matching gaps at all scales
(Sections~\ref{sec:category} and~\ref{sec:transport}). We then prove
Theorem~\ref{main:add} in Section~\ref{sec:formulas} and the dimension
statements in Section~\ref{sec:dim}. In Section~\ref{sec:smooth} we control
derivatives of the sections by testing finite differences at gap
endpoints. This gives a rank bound for images. Finally, in
Section~\ref{sec:affine}, if $\M$ is not field-type, affine sections
of incidence sets give the sharp bound $\nd B\le\nd Y-k$ for a
definable family $(X_b)_{b\in B}$ of $k$-dimensional subsets of $Y$
with $\nd(X_b\cap X_{b'})<k$ for $b\ne b'$.

\section{A common open set for all scales}\label{sec:category}

Until further notice assume that $\M$ is type~A. Then $\C$ is also
type~A, since it is a reduct of $\M$. It has exactly the same definable
closed sets as $\M$. We work in $\C$ for all the auxiliary constructions.
In particular \emph{definable} without qualification in
Sections~\ref{sec:category} and~\ref{sec:transport} means
$\C$-definable.

Let $U\subseteq\R^n$ be definable and open. To \emph{shrink} $U$ means
to pass to a definable dense open subset of $U$. A closed graph over
$U$ will always be closed relative to the product of $U$ with the
specified target.

\subsection{The category input}

A set is $\Ds$ if it is the union of a definable family of compact sets
$X_{a,e}$, indexed by $a,e>0$, with
\[
 X_{a,e}\subseteq X_{a',e'}\quad\text{for }a\le a',\ e\ge e'.
\]
The two parameters are useful in the absence of multiplication. One can
bound a point by $a$ and keep it at distance at least $e$ from a closed
set. This shows that locally closed definable sets are $\Ds$. Taking the
same bounds in finitely many exhaustions shows closure under finite
unions and intersections. Projecting each compact set shows closure
under coordinate projections.

We use the following two consequences of the strong Baire category
theorem of Fornasiero, Hieronymi and Walsberg
\cite[Theorem~D and its corollary]{FHW}.
\begin{enumerate}
\item A $\Ds$ set has nowhere dense boundary.
\item For a definable family of nowhere dense sets $E_{a,e}\subseteq U$
  increasing as $a$ increases and $e$ decreases,
  \begin{equation*}\label{eq:baire}
     \bigcup_{a,e>0} E_{a,e}\quad\text{is nowhere dense in }U.
     \tag{SB}
  \end{equation*}
\end{enumerate}
For the first assertion apply their theorem to the $\Ds$ set left
after removing the open interior. For the second, take the ambient
closures and apply their corollary. A relatively nowhere dense subset
of $U$ is nowhere dense in the ambient space since $\partial U$ has
empty interior.

We will often use \eqref{eq:baire} for a definable index set $D$
exhausted by a definable family of \emph{finite} sets $D_{a,e}$ with
the same monotonicity. Given a definable family $(E_d)_{d\in D}$ of
nowhere dense sets, apply \eqref{eq:baire} to the finite unions over
$D_{a,e}$. This allows one shrinking for all $d$. The definability of
the exhaustion matters here.

\subsection{Two continuity statements}

Let $L=[-\infty,+\infty]$ with the order topology. Definability on
powers of $L$ means definability on each of the finitely many parts
obtained by specifying which coordinates are infinite and their signs.
In particular closure in $U\times L^q$ is a definable operation.
Use the Hausdorff topology on compact subsets of $L^q$, with the empty
set isolated. For computations in a real cube use the maximum norm and
assign distance $+\infty$ between the empty set and any nonempty set.

\begin{lemma}\label{lem:continuity}
Each of the following conclusions holds after shrinking $U$.
\begin{enumerate}
\item If $F\subseteq U\times L^q$ is definable and closed, the map
      $b\mapsto F_b$ is Hausdorff continuous.
\item If $P\subseteq U\times\R$ is $\Ds$ with finite fibers, then
      $|P_b|$ is locally constant and the entries of $P_b$ in increasing
      order are continuous locally.
\end{enumerate}
Both statements hold simultaneously for definable families indexed by
a set with a finite exhaustion as above. In the second assertion only
the graph at each fixed index has to be $\Ds$.
\end{lemma}

\begin{proof}
For $a>0$ let $c_a:L^q\to[-a,a]^q$ truncate each coordinate at
$\pm a$. Given $e>0$, let $E_{a,e}$ consist of points with no
neighborhood on which the fibers $c_a(F_b)$ have pairwise Hausdorff
distances less than $e$. This is a relatively closed definable set.
Cover the cube by finitely many closed sets of diameter less than $e$.
For each of them the parameters for which the truncated fiber meets it
form a relatively closed set, by compactness of $L^q$. Off the
boundaries of these finitely many sets all the tests are locally
constant, which gives the required distance bound.

Further truncation is nonexpanding, so the $E_{a,e}$ have the
monotonicity in \eqref{eq:baire}. Delete the relative closure of their
union. All the truncated maps are continuous there. In any compatible
metric on $L^q$ the maps $c_a$ converge uniformly to the identity as
$a\to\infty$, which proves the first assertion. This argument uses
only definable metrics on the finite cubes in forming the bad sets.

For the second assertion, each of the conditions
\[
 |P_b|\ge j,\qquad P_b\cap I\ne\varnothing
\]
defines a $\Ds$ set for fixed $j\ge1$ and fixed open interval $I$.
For the first test, project the set of strictly increasing $j$-tuples
in the fiber. Outside the countably many boundaries obtained by using
all $j$ and all bounded intervals with rational endpoints, the
cardinality is locally constant and the fiber map is continuous at
the point. Indeed, at a fiber of size $j$ use the cardinality tests
at $j$ and $j+1$ and disjoint arbitrarily small rational intervals
around the entries. For an empty fiber the first cardinality test
suffices.

We now replace this comeager set by conditions uniform in the family.
The open set of points having a neighborhood on which distinct entries
in each fiber are separated by a common $\eta>0$ is definable and
dense by the preceding argument. For each $e>0$ the closed set where
no neighborhood gives pairwise Hausdorff distances less than $e$ in
$\R$ misses the same comeager set. Apply \eqref{eq:baire} in $e$ and
intersect the resulting dense open set with the local separation locus.
Matching within $\eta/3$ now gives a bijection preserving order and
proves continuity of the ordered entries.

The discarded sets in both constructions are uniformly definable.
In particular no test of equality of two variable finite cardinalities
occurs in their definitions. The finite exhaustion argument after
\eqref{eq:baire} proves the simultaneous assertion.
\end{proof}

\section{Transport of closed relations}\label{sec:transport}

A \emph{thin family} over $U$ is a definable closed graph
$K\subseteq U\times\R$ whose fibers are nowhere dense and contain $0$.
The point $0$ will keep the two ends of the line separate when choosing
representatives of intervals. A \emph{closed relation} on a list of
thin families is a definable relatively closed subset of $U\times\R^q$
whose fiber is contained in the indicated product. Families may be
repeated in this product. We allow $q=0$, so a closed condition on the
base is also a relation.

\begin{theorem}[Transport]\label{thm:transport}
Let $K^1,\ldots,K^l$ be thin families over $U$ with finitely many closed
relations. After shrinking $U$, for $b,b'$ in a common connected
component there are increasing homeomorphisms
\[
 h^i_{b,b'}:K^i_b\longrightarrow K^i_{b'}
\]
that carry each relation onto the corresponding relation. They are
the identity whenever $K^i_b=K^i_{b'}$, and
$h^i_{b',b''}h^i_{b,b'}=h^i_{b,b''}$ on a component. Evaluation at $y$
is jointly continuous in $(b,b',y)$ for $y\in K^i_b$.
\end{theorem}

The equality clause is important. A nowhere dense compact set can have
many increasing self-homeomorphisms. In the quantifier argument we will
need one that fixes \emph{every} point when the set stays fixed while
other families move.

\begin{proof}
Adjoin both infinities to every fiber and take the closure of each
relation in $U\times L^q$. These compactified relations lie on the
compactified families and agree with the original relations at real
tuples. By Lemma~\ref{lem:continuity} shrink so that all these compact
fibers vary continuously. This includes local constancy for the nullary
relations.

\smallskip\noindent
\emph{A finite list at each scale.}
For the moment suppress the superscript on $K$. Put a cut at the
midpoint of every bounded complementary interval of $K_b$. In an
unbounded complementary interval put it one unit from the finite
endpoint. Call the intervals gaps, assigning length $+\infty$ to
the rays. Fix the same unit for all families. We will use the lists
\[
 P^K_{a,e}(b)=
 \{c:\ c\text{ is a cut},\ |c|\le a,\ \text{the gap has length at least }e\}.
\]
We need all gaps to appear, the individual lists to be finite and the
scale indices themselves to have a definable finite exhaustion. Choose
the indices once, allowing parameters.
\begin{itemize}
\item If there is an unbounded definable $A\subset(0,\infty)$ finite
      in every bounded interval, choose one. Otherwise put
      $A=\{+\infty\}$.
\item If there is a definable $D\subset(0,1]$ accumulating at zero
      and finite above every positive threshold, choose one. Otherwise
      put $D=\{0\}$.
\end{itemize}
Use $(a,e)\in A\times D$. The bounds $a\le r$ and $e\ge s$ give a
finite exhaustion for $r,s>0$, omitting the bound on any of the
singleton choices. Increasing $a$ and decreasing $e$ refines the
lists by inclusion, and every cut appears.

To see finiteness, first restrict the midpoints to any bounded window.
For $e>0$ they are $e$-separated. If $e=0$ and there were infinitely
many, infinitely many would belong to gaps of length at most one.
These gaps lie in an enlarged bounded window. Their lengths form a
definable set finite above every positive threshold, by disjointness.
Infinitely many gaps give infinitely many distinct lengths by the same
argument. This would supply the missing $D$. Finally, if $a=+\infty$
and a list were infinite, the positive absolute values of its entries
would supply the missing $A$. In these arguments the fiber parameter
and the bounds of the window are allowed as parameters.

For each fixed scale the graph of $P^K_{a,e}$ is $\Ds$. Indeed the
condition that $u,v$ belong to the compactified fiber, $u\le v$ and
the open interval between them misses it is closed in $U\times L^2$.
An intervening point would persist near the limit by Hausdorff
continuity. Impose $u<v$ and split into the bounded case and the two
ray cases. In the finite coordinates of each case we have a relatively
closed condition intersected with constructible conditions. Imposing
the cut rule and scale bounds and projecting gives the assertion.
Lemma~\ref{lem:continuity} now gives one shrinking for all lists of
all families.

\smallskip\noindent
\emph{Matching finite partitions.}
Fix a component of the resulting base. At a given scale the number of
cuts is constant there and they move continuously in order. Consecutive
cuts, using the infinities as exterior bounds, enclose closed intervals
whose intersections with the compactified fiber partition it into
nonempty cells. Internal cuts miss the fiber. Between cuts in different
gaps there is a fiber point, and the two extreme cells contain the
respective infinities.

For a product of cells, specified by their positions in these lists,
the condition that a compactified relation meets the product is locally
constant. A point of intersection persists in the product under small
motions, by continuity of the relation and the fact that the internal
bounds miss the fiber. Conversely a limit of intersections gives an
intersection by compactness. Also, for two comparable scales, the
position of each coarser cut in the finer list is locally constant,
by continuity and separation in the finer list. All of these data are
therefore constant on the component. We use connectedness for each
test separately. The neighborhoods of local constancy may depend on
the scale.

\smallskip\noindent
\emph{From cells to points.}
Given a point at $b$, take the cell containing it at each scale and
match by position at $b'$. The matched cells have the finite
intersection property, since finitely many scales have a common
refinement. The partitions separate points. Between any two distinct
points of the compactified fiber there is a complementary gap, whose
cut eventually occurs. Compactness and separation give a unique point
in the intersection of the matched cells.

This rule is increasing, composes as stated, and has the reverse rule
as inverse. Equal fibers have identical lists. The extrema match, so
the rule restricts to the real fibers. For a tuple in a relation, every
matched product of cells meets the compactified relation at $b'$.
Applying compactness inside that relation and using common refinements
gives the matched tuple in the relation. The reverse rule gives equality.

Finally, let $(b_j,b'_j,y_j)\to(b,b',y)$ in the domain of evaluation
on a component. Take any convergent subsequence of the images in $L$.
At each fixed scale the source cell position eventually agrees with
that of $y$, since its internal bounds avoid $y$. The subsequential
limit belongs to the matched cell at every scale, and so equals the
image of $y$. This proves joint continuity and finishes the proof.
\end{proof}

\section{Reducing real quantifiers}\label{sec:formulas}

The transport theorem applies only to thin families. The next lemma
explains how such a family can replace the whole line as the domain
of a quantifier.

\begin{lemma}[Sampling the gaps]\label{lem:sample}
Let $W$ be a $\C$-definable dense open subset of $U\times\R$. Remove
$U\times\{0\}$ from $W$ and let $B$ be its relative complement. Then
after shrinking $U$, both $B$ and the family given by
\[
 T_x=B_x\cup\{\text{the cut of each gap of }B_x\}
\]
are thin families. The cuts are those used in Theorem~\ref{thm:transport}.
\end{lemma}

\begin{proof}
For $a,e>0$, the parameters $x$ for which $B_x$ contains a closed
interval of length $e$ in $[-a,a]$ form a relatively closed set, by
compactness. This set has empty interior. Indeed it is covered by the
countably many closed sets on which $B_x$ contains a fixed nondegenerate
interval with rational endpoints. Each has empty interior since $W$
is dense, so Baire's theorem applies. Use \eqref{eq:baire} and shrink
to make all $B_x$ nowhere dense. Shrink again for continuity of
$B_x\cup\{\pm\infty\}$ by Lemma~\ref{lem:continuity}.

Each $T_x$ is nowhere dense since just one point was added in each gap.
For closedness consider a convergent sequence of parameters with cuts
tending to a finite point. Pass to a subsequence of one gap type.
For bounded gaps the endpoints have the same weak sign since $0\in B_x$
at every parameter. Bounded midpoints therefore give bounded endpoints.
Take their limits. Coincident limits give a point of the limiting fiber.
Distinct limits bound a gap by continuity, so the limiting midpoint is
its cut. In a ray the finite endpoint converges, and continuity again
precludes an intervening point in the limiting ray.
\end{proof}

Use a relational language with predicates for the closed sets defining
$\C$, and symbols $P$ whose interpretations are arbitrary subsets of
specified $K^m$, $K\in\K$. We call an assignment of these latter
interpretations $\lambda$. Real parameters are fixed. We can write
order and operations in this language by complementation and closed
graphs, introducing real variables for terms.

\begin{definition}
A \emph{presentation} over $U$ consists of finitely many thin families,
finitely many closed relations on them, and a single first-order formula
on the fibers. Its variables range over specified thin fibers. Its
predicates are the closed relations and the symbols $P$ on constant
families $K\cup\{0\}$, interpreted as false off $K^m$. The families
and closed relations are $\C$-definable and independent of $\lambda$.
\end{definition}

For a fixed base point the presentation is an ordinary many-sorted
formula. On a further shrinking, transport identifies these structures
on each component, simultaneously for every $\lambda$. Indeed it fixes
the constant families pointwise. Equality on a sort is preserved, and
equality across different sorts can be included as a closed relation.

\begin{proposition}[Presentation]\label{prop:presentation}
Let $\varphi(x,z)$ be a formula in the real language just described.
Let $x\in U$, and prescribe a thin family over $U$ for each input
coordinate of $z$. After shrinking $U$, there is a presentation
containing these families that agrees with $\varphi$ for every allowed
$z$ and every $\lambda$.
\end{proposition}

\begin{proof}
We induct on the formula, with the assertion for every open base and
every list of thin inputs. A closed predicate restricts to a closed
relation. For an atom $P$ introduce copies of its arguments in the
constant family $K\cup\{0\}$, require equality to the arguments by
closed relations, and apply $P$ to the copies and existentially quantify them. This works also for
arguments given by base coordinates. Boolean operations combine the
lists after intersecting the open bases, identifying the input families.

Suppose the formula is $\exists t\,\psi(x,t,z)$. First apply the
induction hypothesis to $\psi$ with base $(x,t)\in U\times\R$ and
the prescribed families for $z$ pulled back from $U$. Apply
Theorem~\ref{thm:transport} to the resulting presentation. We obtain
a dense open $W\subseteq U\times\R$ on which, for fixed $x$,
\[
 t\longmapsto\{z:\psi^\lambda(x,t,z)\}
 \quad\text{is constant on each interval component of }W_x.
\]
Indeed that interval lies in one component of $W$, and the transports
between its points are the identity on the input fibers. This works
for all $\lambda$ with the same $W$.

Use Lemma~\ref{lem:sample}. Removing the zero section only subdivides
intervals of constancy. Every witness outside the remaining $W_x$ is
kept, and every witness in it can be replaced by its gap's cut. Thus
on the shrunk base,
\[
 \exists t\in\R\ \psi^\lambda(x,t,z)
 \quad\Longleftrightarrow\quad
 \exists t\in T_x\ \psi^\lambda(x,t,z).
\]
The first presentation of $\psi$ was valid only on $W$.
Apply the induction hypothesis to $\psi$ again, this time with base
$x$ and with $t$ an additional thin input in $T_x$. This presentation
is valid also at the exceptional witnesses. Quantifying $t$ in it
finishes the proof. Both applications used the proper subformula
$\psi$.
\end{proof}

\begin{corollary}[Simultaneous constancy]\label{cor:constancy}
For a formula $\theta(x,z)$ with $z$ in a fixed product of members
of $\K$, there is a $\C$-definable dense open set in the $x$-space
on each component of which
\[
 x\longmapsto\{z:\theta^\lambda(x,z)\}
\]
is constant for every $\lambda$.
\end{corollary}

\begin{proof}
Adjoin $0$ to the fixed sets if necessary. Present the formula and
apply transport, which fixes all the input sets.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:add}]
Taking the empty tuple for $z$ in Corollary~\ref{cor:constancy} proves the boundary
assertion, since components of open sets in Euclidean space are open.
This gives (1) $\Rightarrow$ (3), and (3) $\Rightarrow$ (2) follows
by reduct.

For the converse, suppose $(E,\prec)$ is a dense $\omega$-order in
$\M$. Restrict to a bounded interval of density, retaining order type
$\omega$. The function
\[
 \delta(x)=\min\bigl(\{1\}\cup\{|x-y|:y\in E,\ y\prec x\}\bigr)
 \qquad (x\in E)
\]
is positive since each initial segment is finite. For $e>0$ the points
with $\delta(x)\ge e$ are $e$-separated and hence finite. The part
of the closure of its graph at positive heights is therefore exactly
the graph. Its domain $E$ is definable in $\C$. This countable set is
dense in an interval, contradicting (2).
\end{proof}

\begin{remark}[Uniformity in real parameters]\label{rem:uniformity}
For $\varphi(x,p)$ the closed exceptional sets in Theorem~\ref{main:add}
can be chosen as a $\C$-definable family $F_p$ with nowhere dense
fibers in $x$. Carry out the constructions with $p$ fixed, taking
closures and neighborhoods in the indicated fibers. The two scale sets
were chosen once in $\C$. The shrinkings in Lemma~\ref{lem:continuity}
use only separation and oscillation, and those in
Lemma~\ref{lem:sample} use interval containment and continuity.
All are first-order tests uniform in $p$. Neither components nor
transport maps enter these tests.
\end{remark}

\subsection{Relative interiors}

Strong noiselessness asks for the interior or nowhere dense dichotomy
in every definable subspace, with its relative topology. By
\cite[Theorem~2.17]{W} it is equivalent, for expansions of the real
ordered additive group, to noiselessness together with the absence
of a definable Cantor set in the line. Here a Cantor set is a nonempty
compact nowhere dense set without isolated points. The same theorem
identifies strong noiselessness with generic local o-minimality, meaning
that every definable subset of the line has a dense definable relatively open
subset at whose points the original set is locally a finite union of
points and intervals.

\begin{corollary}\label{cor:strong}
The open core $\C$ is strongly noiseless if and only if $\M$ is type~A
and defines no Cantor set in the line. In particular, if $\M$ defines
no isomorphic copy of $(\mathcal P(\N),\N,\in,s)$, with $s$ the
successor map, then $\C$ is generically locally o-minimal.
\end{corollary}

\begin{proof}
Cantor sets are closed. Apply Theorem~\ref{main:add} and the preceding
characterization. For the last assertion, either a dense $\omega$-order
or a definable Cantor set yields such a copy by
\cite[Theorems A and B]{HWs}.
\end{proof}

This proves Conjecture~2 of \cite[p.~9]{W}. The distinction between
the two forms of noiselessness is visible in the example of \cite{FKMS}.
In a Cantor set the endpoints of complementary intervals form a
definable relatively dense and codense subset.

\section{Dimension from transport}\label{sec:dim}

In the rest of the paper $\M$ is type~A and \emph{definable} means
$\Sx$-definable unless specified otherwise. We first cover a set by a closed set of the same dimension
using only the original predicates. We then find
a copy of an open box inside the set itself.

\begin{lemma}[Closed covers]\label{lem:cover}
Fix a formula in $n$ variables and $0\le d\le n$. There is one closed
$\C$-definable set $Y$ with $\nd Y\le d$ containing all instances of
dimension at most $d$ as $\lambda$ varies.
\end{lemma}

\begin{proof}
For $d<n$ apply Theorem~\ref{main:add} to the formulas for the finitely
many projections to $d+1$ coordinates. Each such projection of an
instance of dimension at most $d$ has empty interior, hence lies in
its boundary. Intersect the inverse images of the common closed
exceptional sets. Each indicated projection of this intersection
has empty interior. For $d=n$ take $Y=\R^n$.
\end{proof}

In particular every definable nowhere dense subset of the line lies
in a member of $\K$. Thus $\Sx$ already names every subset of each
of its zero-dimensional definable sets, by applying this observation
to the coordinate projections and taking a finite union of the
resulting closed sets. Also, $\Sx$ is strongly noiseless precisely
when all members of $\K$ are countable. Indeed an uncountable closed
subset of the line contains a Cantor set, which in this case is named
in $\Sx$. Conversely any definable Cantor set would lie in a member
of $\K$.

\begin{proposition}[Products over maximal projections]\label{prop:product}
Write $X\subseteq\R^d\times\R^k$ with $\nd X=d$. There is a
$\C$-definable dense open $V\subseteq\R^d$ such that for every
component $C$ of $V$ and $b\in C$ there is a homeomorphism
\[
 C\times X_b\ \longrightarrow\ X\cap(C\times\R^k)
\]
over $C$. It acts on the last $k$ coordinates by the restrictions of
the order-preserving maps of Theorem~\ref{thm:transport}. For a fixed
formula the same $V$ and ambient fiber maps work for all instances
of dimension at most $d$.
\end{proposition}

\begin{proof}
For each of the last $k$ coordinates project to that coordinate and
the first $d$. The proof of Lemma~\ref{lem:cover} puts each projection
in a closed nowhere dense $\C$-definable set. Apply
Lemma~\ref{lem:sample} to its complement. After shrinking, each closed
set with the zero section added is a thin family over the base.
Their product contains every $X_x$.

Use Proposition~\ref{prop:presentation} for membership in $X$ with
these last coordinates as thin inputs, and apply
Theorem~\ref{thm:transport}. Write $h_{b,x}$ for the product of its
maps on the input families. For $(x,z)\in C\times X_b$ the desired
map is $(x,z)\mapsto(x,h_{b,x}(z))$. It is a homeomorphism by joint
continuity in both directions. All the choices were simultaneous in
the asserted range of instances.
\end{proof}

\begin{proof}[Proof of the dimension equalities in Theorems~\ref{main:field}
and~\ref{main:geom}]
Choose the first $d$ coordinates so the projection of $X$ has interior.
Over a component meeting this interior choose $b$ with $X_b\ne\varnothing$
and one point in $X_b$. Its image under the product homeomorphism
gives an embedded copy of an open subset of $\R^d$ in $X$. For $d=0$ use a singleton.
With $Y$ as in Lemma~\ref{lem:cover}, monotonicity of covering dimension
on metric spaces and \cite[Proposition~5.7]{FHW} for the closed set $Y$
give
\[
 d\le\topd X\le\topd\cl X\le\topd Y=\nd Y\le d.
\]
Also $\nd\cl X=d$ by containment in $Y$.

When $\M$ expands the real field and does not define $\Z$,
\cite[Theorem~A]{HM} gives $\ad Y=\nd Y$. Consequently
\[
 d\le\topd X\le\hd X\le\pd X\le\ad X\le\ad Y=d.
\]
Together with Theorem~\ref{main:add} this proves Theorem~\ref{main:field}.
If $\M$ merely defines multiplication by every real scalar, the same
argument up to Hausdorff dimension uses \cite[Theorem~5.8]{FHW} for $Y$.
\end{proof}

\subsection{The fiber formula}

For an arbitrary definable family, the locus on which the fiber has
a specified dimension is definable by testing coordinate projections
for interior. Also, finite unions take the maximum of the dimensions.
Indeed a finite union of projections with empty interior is nowhere
dense by Theorem~\ref{main:add}.

\begin{proposition}\label{prop:fibers}
For a definable $X\subseteq\R^m\times\R^n$,
\[
 \nd X=\max_{0\le j\le n}
 \bigl(\nd\{a\in\R^m:\nd X_a=j\}+j\bigr).
\]
\end{proposition}
\begin{proof}
First take $n=1$. Write $A$ for the projection to $\R^m$ and suppose
$A\ne\varnothing$, with $\nd A=d$. Always $d\le\nd X\le d+1$.
It suffices by finite unions to treat the two possible dimensions of
the nonempty fibers separately.

If all the nonempty fibers have interior, fix a projection of $A$ to
$d$ coordinates with interior. Project the sets
$\{a:J\subseteq X_a\}$ to the same coordinates for nondegenerate open
intervals $J$ with rational endpoints. The projections cover an open
box. By Baire's theorem and noiselessness, one of them has interior,
giving $\nd X=d+1$.

Suppose all fibers have empty interior. If $\nd X=d+1$, there are
$d$ base coordinates $u$ and a box $V\times I$ in the projection
of $X$ to $(u,t)$, where $t$ is the last coordinate. Write $z$ for
the other base coordinates. For every $z_i$ the projection of $A$
to $(u,z_i)$ has empty interior. It lies in a closed nowhere dense
$\C$-definable set by Theorem~\ref{main:add}. By
Lemma~\ref{lem:sample} we may choose $u\in V$ so that the fibers of
all these covers at $u$ belong to $\K$. Thus all possible $z$ for
this $u$ lie in a fixed product of members of $\K$.

Corollary~\ref{cor:constancy} now gives an open subinterval of $I$
on which
\[
 \{z:(u,z,t)\in X\}
\]
is constant in $t$. It is nonempty. Any one of its elements gives
an interval in a single original fiber, a contradiction. This is
where we need constancy for all thin inputs together.

For the induction write the fiber variables as $(v,t)$ with $t$ last,
and put $A_i=\{(u,v):\nd X_{u,v}=i\}$ for $i=0,1$. The case just proved
gives
\[
 \nd X=\max_i(\nd A_i+i),\qquad
 \nd X_u=\max_i(\nd (A_i)_u+i).
\]
Apply induction to $A_0,A_1$. On each piece of the finite partition
of $u$-space by the two dimensions $\nd(A_i)_u$, including $-\infty$,
the second maximum is fixed. Taking the maximum over these pieces
in the first equality gives the formula.
\end{proof}

Apply Proposition~\ref{prop:fibers} to the graph of $f$ in the two
coordinate directions to obtain the map formula of
Theorem~\ref{main:geom}. In particular definable maps cannot increase
dimension, and dimensions add on products of nonempty definable sets.

\section{Smooth sections}\label{sec:smooth}

The order maps in Theorem~\ref{thm:transport} give continuous sections
$x\mapsto h_{b,x}(y)$ through the points of a thin fiber. At a gap
endpoint such a section is locally definable. A general point is a
limit of endpoints. To pass smoothness to the limit we arrange weak
signs of finite differences on the same open set for all the endpoint
sections. The signs yield interior derivative bounds.

\begin{lemma}\label{lem:regularity}
Fix an integer $r\ge1$. In Theorem~\ref{thm:transport} we can shrink
further so that on each component $C$, for any fixed $b\in C$, the
sections
\[
 g_y(x)=h^i_{b,x}(y),\qquad y\in K^i_b,
\]
are all $C^r$ on $C$. Their derivatives in $x$ through order $r$ are
jointly continuous in $(x,y)$. If $\M$ is not field-type, the sections
can all be taken affine.
\end{lemma}

\begin{proof}
A gap selected at a given scale is carried to the gap of the matched
cut. Indeed its two endpoints in $L$ are the last point below and the
first point above that cut in the compactified fiber, and the matching
preserves the partition at this scale. Thus the finite endpoints
follow continuous sections. Near any base point we can isolate one
cut in a fixed open interval meeting the moving list in exactly one
entry. The corresponding finite endpoint is then a $\C$-definable
function on this neighborhood.

We will impose local conditions on these functions. At any fixed scale
there are only finitely many functions locally. A first-order condition
on their germs can be tested uniformly in the scale by quantifying
the isolating interval, the choice of side and the base neighborhood.
The germ is independent of the isolating interval by continuity of
the ordered entries. In particular, if each function fails such a test
on a locally nowhere dense set, the set where some function fails it
is nowhere dense at the given scale. We may discard its union over
all scales, together with the closure, by \eqref{eq:baire}.

\smallskip\noindent
\emph{Testing finitely many directions.}
We may take $r\ge2$ and $n\ge1$, where $n$ is the base dimension.
We use the one-variable regularity theorem of Hieronymi and Walsberg
\cite[Theorem~4.1]{HW} and adapt their finite-difference argument
\cite[\S\S4 and 6]{HW} to control limits of endpoint sections.
For $v\in\Z^n\setminus\{0\}$ and $j\ge1$ write
\[
 D_v=v\cdot\nabla,\qquad
 \Delta^j_{h,v}g(x)=\sum_{i=0}^j(-1)^{j-i}\binom ji g(x+ihv)
 \quad(h>0).
\]
Choose a finite set of these directions such that, for every
$1\le j\le r+1$, the operators $D_v^j$ span the constant coefficient
homogeneous differential operators of order $j$. Indeed, a linear
functional annihilating all $D_v^j$ with $v$ integral gives a polynomial in $v$ vanishing on $\Z^n$, hence the zero
polynomial. The multinomial formula then shows that the functional
is zero.

For each chosen $v$, $1\le j\le r+2$ and local endpoint function $g$,
test whether there is a box about the base point on which
$\Delta^j_{h,v}g(x)\ge0$ whenever all its arguments lie in the box.
This defines an open locus $O^+_{v,j}$. Use the reverse sign for
$O^-_{v,j}$. Integer directions make these tests first-order in the
additive language with $g$.

Their union is dense. Inside any given box take a smaller open
parallelepiped of the form $w+tv$, with $w$ in an open box in a transverse coordinate hyperplane and $t$ in a bounded interval.
For fixed $w$ the continuous function $t\mapsto g(w+tv)$ is definable.
By \cite[Theorem~4.1]{HW} it is $C^j$ on a subinterval. Its $j$th
derivative has a weak constant sign on a smaller interval, and repeated
integration gives the same sign of the $j$th differences there.
For a fixed sign and a fixed closed nondegenerate subinterval with
rational endpoints, the set of $w$ for which all these differences
have that sign on the subinterval is relatively closed, by continuity.
These countably many sets cover the transverse box. Baire's theorem
gives one with interior. The corresponding smaller parallelepiped
contains an open box on which the test holds.

Discard the complement of the union and the boundaries of both open
loci, simultaneously for all endpoints, scales, directions and orders
as above. On each resulting component the two tests for any one
endpoint section, direction and order are locally constant and at
least one holds. Thus one weak sign holds locally throughout the
component.

\smallskip\noindent
\emph{Passing to a limit of endpoints.}
On any box where the test holds, divide the differences by $h^j$ and
let $h$ tend to zero against a nonnegative smooth test function of
compact support. This gives the same sign for the distributional
derivative $D_v^j g$, and the sign holds on the component by locality.
Finite gap endpoints are dense in the real fiber since it is closed
and nowhere dense. For an arbitrary $y$ take endpoints converging to
$y$ at $b$. The corresponding sections converge locally uniformly to
$g_y$ by Theorem~\ref{thm:transport}. Pass to a subsequence with a
fixed list of signs, one for each $(v,j)$. The distributional
inequalities persist in the limit.

Take boxes $Q\Subset Q'\Subset C$, with $\Subset$ denoting compact
containment. Mollify a section $g$ inside $Q'$ with a nonnegative
smooth kernel of sufficiently small support. On an intermediate box
the indicated directional derivatives of the mollification $G$ have
their assigned weak signs. For $1\le j\le r+1$, $D_v^jG$ is monotone
along $v$ by the sign of $D_v^{j+1}G$. Its value lies between the
two one-sided secant slopes of $t\mapsto D_v^{j-1}G(x+tv)$ at zero.
A bound $B$ on the preceding derivative gives a bound $2B/h$ for
$|D_v^jG(x)|$ when $x\pm hv$ stay in the preceding box. Iterating
on nested boxes, and using the spanning property, gives
\[
 \|G\|_{C^{r+1}(\overline Q)}
 \le c(Q,Q',r)\sup_{Q'}|g|.
\]
The constant is independent of the signs and the mollification radius.
By Arzel\`a--Ascoli, letting the radius tend to zero gives $g\in C^r$
and relative compactness in $C^r(\overline Q)$ for sections bounded
uniformly on $Q'$. When $y_j\to y$, the sections converge uniformly on
$\overline{Q'}$ by transport, so relative compactness upgrades this to
$C^r$ convergence on $\overline Q$. This proves joint continuity
of the derivatives.

Finally suppose $\M$ is not field-type. On every box of local
definability of an endpoint section, its restrictions in directions
$e_i$ and $e_i+e_j$ are definable $C^2$ functions of one variable.
They are affine by \cite[Fact~1.1]{HW}. Thus its Hessian vanishes.
This holds for every endpoint section, and passes to every section
by the $C^2$ convergence just proved. Connectedness gives affinity
on the component.
\end{proof}

\begin{theorem}[Selection]\label{thm:selection}
Let $X\subseteq\R^n\times\R^m$ be definable, and fix an integer $r\ge1$.
There is a $\C$-definable dense open $V\subseteq\R^n$ such that on
each component $C$ either all fibers are empty or there is a $C^r$
map $s:C\to\R^m$ with $(x,s(x))\in X$ throughout $C$.
If $\M$ is not field-type, $s$ can be taken affine.
For a fixed formula the same $V$ works for all $\lambda$.
\end{theorem}

\begin{proof}
Write the fiber variables as $z_1,\ldots,z_m$. Apply the witness
reduction in the proof of Proposition~\ref{prop:presentation} to
$z_1$ with the remaining variables existentially quantified. Having
restricted $z_1,\ldots,z_{j-1}$, keep them as thin inputs and apply the
same reduction to $z_j$, with all later variables still quantified.
The new thin family depends only on $x$ and works for all the earlier
inputs. After finitely many shrinkings every nonempty fiber meets the
product of the resulting families.

Present membership in $X$ on this product, apply transport and then
Lemma~\ref{lem:regularity}. If a fiber over $C$ is nonempty, transport
a single tuple in its intersection with the product. This gives the
desired section over all of $C$.
\end{proof}

For a maximal projection the proof of Proposition~\ref{prop:product}
already puts the whole fiber in a product of thin families.
Lemma~\ref{lem:regularity} upgrades the sections through \emph{all}
its points at once. In fact any continuous section on a connected
open subset there is of this form. In product coordinates its fiber
coordinate takes values in a totally disconnected space, and hence
is constant. Taking one section over a box proves the lower bound
for the graph assertion of Theorem~\ref{main:geom}. The other bound
follows by projection. This completes its proof.

\begin{corollary}[Rank bound]\label{cor:rank}
Let $A\subseteq\R^n$ and $f:A\to\R^m$ be definable. Suppose that
for each $a\in A$ there exists a linear map $L_a$ of rank at most $q$
such that
\[
 f(x)-f(a)=L_a(x-a)+o(\|x-a\|)\qquad(x\to a,\ x\in A).
\]
Then $\nd f(A)\le q$.
\end{corollary}
\begin{proof}
Suppose $d=\nd f(A)>0$ and choose a coordinate projection $\pi$ onto
$d$ coordinates for which $\pi f(A)$ has interior. By
Theorem~\ref{thm:selection} applied to $\pi f(x)=u$ there is a $C^1$
map $s$ on an open box with $\pi f(s(u))=u$. Substitution in the
displayed expansion gives $\pi L_{s(u)}Ds(u)=I_d$, so $d\le q$.
\end{proof}

Over the real field the locus admitting such a relative differential
of rank at most $q$ is definable for any definable map. Its image has
Assouad dimension at most $q$, by the metric dimension equality proved
for $\Sx$ in Section~\ref{sec:dim}. In particular, for a map on an
open set the image of the differentiability points of rank less
than $m$ is nowhere dense and Lebesgue null. For globally $C^1$ maps
in restrained fields the nowhere density of singular values is due to
Fornasiero \cite[Theorem~1.14(II)]{F}.

\section{Affine sections and field-type}\label{sec:affine}

In the absence of field-type, Theorem~\ref{thm:selection} gives affine
sections of incidence sets. The dimension of the ambient set then limits
how many parameters can give essentially different fibers.

\begin{theorem}\label{thm:incidence}
Suppose $\M$ is not field-type. Let $(X_b)_{b\in B}$ be a definable
family of $k$-dimensional subsets of a definable set $Y$, and write
$p=\nd B$, $N=\nd Y$, with $p,k\ge0$. Outside a definable subset of
$B$ of dimension less than $p$ one has
\[
 \nd\{b'\in B:\nd(X_b\cap X_{b'})=k\}\ \ge\ p+k-N.
\]
In particular, if $\nd(X_b\cap X_{b'})<k$ for $b\ne b'$, then
\begin{equation*}\tag{*}\label{eq:bound}
                    \nd B\le\nd Y-k.
\end{equation*}
Parallel coordinate slices attain equality.
\end{theorem}

\begin{proof}
Choose $p$ parameter coordinates $u$ and $k$ point coordinates $v$
so that the incidence set $\{(b,y):b\in B,\ y\in X_b\}$ has a projection
with interior in $(u,v)$. To see that we can do this, first partition
$B$ according to a choice of $k$ coordinates on which $X_b$ projects
with interior. Some part has dimension $p$. Choose $p$ coordinates $u$ on which this part projects with interior.
Over its $u$-projection every projected $v$-fiber has interior.
Proposition~\ref{prop:fibers} gives dimension $p+k$ for this projection
of the incidence set.

On a box $U\times V$ the affine case of Theorem~\ref{thm:selection}
gives a section
\[
  (u,v)\longmapsto (b(u,v),y(u,v)),\qquad
  y(u,v)=c+Mu+Lv.
\]
An affine map of a box into a set of dimension $p$ has rank at most $p$,
by projection onto independent output coordinates. Since the selected
coordinates of $b(u,v)$ are $u$, this rank bound forces $b(u,v)$ to be
independent of $v$. Write it as $b(u)$.

Likewise $\rk[M\ L]\le N$. The selected coordinates of $y(u,v)$ are
$v$, so $\ker[M\ L]=\ker M\times\{0\}$. Thus $\dim\ker M\ge p+k-N$.
For every $u'\in (u+\ker M)\cap U$, both $X_{b(u')}$ and $X_{b(u)}$
contain $y(u,V)$, which projects onto $V$. The parameters $b(u')$
project onto a relatively open subset of a translate of $\ker M$.
Projecting further onto independent coordinates proves the desired
lower bound at $b(u)$. This use of affine pieces requires only their
containment in the given sets.

The exceptional locus is definable by the projection test for fiber
dimensions. If it had dimension $p$, the same argument applied to the
restricted family would give a parameter in that locus satisfying the
bound even when only overlaps within the locus are counted. This is
impossible. Finally, under pairwise dimension drop, the set in the
display consists of $b$ alone.
\end{proof}

\begin{corollary}\label{cor:field}
The following conditions are equivalent.
\begin{enumerate}
\item $\M$ is field-type.
\item $\C$ is field-type.
\item $\Sx$ defines a field of positive dimension.
\item Some definable family with pairwise dimension drop violates
      \eqref{eq:bound}.
\end{enumerate}
\end{corollary}
\begin{proof}
Ordered field operations on an interval are continuous in its order
topology. Their graphs are relatively closed in a power of the interval,
so they are available in $\C$. This gives (1) $\Rightarrow$ (2) $\Rightarrow$ (3).
For a definable field $F$ of dimension $d>0$ take the graphs
\[
       X_{a,b}=\{(x,ax+b):x\in F\}\subseteq F^2,\qquad (a,b)\in F^2,
\]
using the field operations of $F$. By the fiber formula $p=N=2d$
and $k=d$. Two distinct graphs meet in at most one point, so
\eqref{eq:bound} fails. The last implication is
Theorem~\ref{thm:incidence}.
\end{proof}

Hieronymi and Walsberg considered positive-dimensional $\Ds$ fields
in type~A \cite[Theorem~A]{HW}, and Walsberg considered definable fields
under generic local o-minimality \cite[Theorem~10.22]{W}.
The dimension of $Y$ in Theorem~\ref{thm:incidence} is essential
when comparing the curve criteria in part~(3) of each of those
statements. For curves in a two-dimensional set, a family of dimension two with
pairwise zero-dimensional intersections forces field-type. For arbitrary
ambient dimension, as in the cited formulations, consider in the pure
ordered additive group
\[
  X_{s,t}=\{(s,t,z):z\in\R\}\cup\{(0,0,0)\},
           \qquad (s,t)\in(1,2)^2.
\]
Each pair of distinct members intersects in exactly one point, and
$2=3-1$ attains \eqref{eq:bound}. In the affine argument of
\cite[p.~22]{HW}, two parameter directions may have independent
images in $\R^{n-1}$. The kernel computation above accounts for this
possibility. Our use of \cite{HW} in Lemma~\ref{lem:regularity} is
confined to the one-variable results, Theorem~4.1 and Fact~1.1.

\subsection*{A local consequence for groups}

The same rank calculation gives a local additive law for any
positive-dimensional definable group $G$ when $\M$ is not field-type.
Put $d=\nd G$. There is an injection $h$ from a box about $0$ in
$\R^d$ to $G$ such that
\[
            h(s+t)=h(s)h(t)
\]
whenever all three arguments lie in the box. There are fixed left
and right translates of $h$ which are affine in the ambient coordinates.

Indeed, use a maximal projection of $G$ for each of the inputs to
multiplication. After recentering the two input boxes, affine selection
for the graph of multiplication gives
\[
         a(s)b(t)=c+Ms+Lt.
\]
As in Theorem~\ref{thm:incidence}, the first selected input depends
only on $s$ and the second only on $t$, and both maps are injective.
Cancellation makes $M,L$ injective. Since the output lies in $G$,
$[M\ L]$ has rank $d$, so the two ranges coincide. Reparametrize
$t$ linearly to make $L=M$ and restrict to a common box. Then
$h(s)=a(0)^{-1}a(s)=b(s)b(0)^{-1}$ has the required property by
$a(s)b(t)=a(s+t)b(0)$.

In particular $G$ has an element of infinite order. On a smaller box
whose pairwise sums and differences stay in the first box, the images
commute. For fixed $n\ge1$ the points with $h(s)^n=1$ form a discrete
set there. Two such points with sufficiently small difference $u$
satisfy $h(nu)=h(u)^n=1$, hence $u=0$. A countable union of discrete
sets cannot cover the box.

\end{document}